\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs,needspace}
\usepackage[letterpaper,textwidth=6.2in,textheight=9in,centering]{geometry}
\usepackage[expansion=false]{microtype}

\usepackage{xcolor,tikz,listings}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing}
\usepackage{xurl}
\definecolor{ink}{HTML}{16394C}
\definecolor{ocean}{HTML}{036B76}
\definecolor{rust}{HTML}{983E1E}
\definecolor{slate}{HTML}{495766}
\usepackage[pdfencoding=auto,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ocean]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Ce Shen},pdftitle={Exact Scale Selection for MXINT8 with lean-microscaling},
  pdfkeywords={microscaling, block floating point, optimal quantization, rounding, formal verification, Lean 4}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}

\newcommand{\code}[1]{{\small\ttfamily\detokenize{#1}}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\githome}{https://github.com/shencebebetterme}
\tikzset{box/.style={draw=ink,rounded corners=1pt,fill=ink!3,align=center,
  inner sep=5pt,font=\small},arr/.style={-{Stealth[length=4.4pt]},semithick,ink}}
\makeatletter
\renewcommand{\@settitle}{%
  \begin{center}\Large\bfseries\@title\par\end{center}}
\renewcommand{\@setauthors}{%
  \begingroup\centering\normalfont
  \vskip 1em
  {\small\scshape\authors\par}\vskip .35em
  \footnotesize
  \def\address##1##2{##2\par}%
  \def\email##1##2{\href{mailto:##2}{\texttt{##2}}\par}%
  \addresses
  \endgroup
  \global\let\addresses\@empty}
\makeatother
\title[MXINT8 scale selection with lean-microscaling]{Exact Scale Selection for MXINT8\\with \texttt{lean-microscaling}}
\author{Ce Shen}
\address{Beijing Institute of Mathematical Sciences and Applications (BIMSA)\\
Huairou District, Beijing 101408, China}
\email{shence@bimsa.cn}
\date{December 30, 2026}

\newcommand{\sse}{\mathcal E}
\newcommand{\mxsrc}[2]{\href{\githome/lean-microscaling/blob/c7a25c9a7d8365453bc904ad194d8243eb923480/Microscaling/INT8/#1.lean}{\code{#2}}}
\begin{document}
\begin{abstract}
The Lean~4 library \texttt{lean-microscaling} maps 32 inputs to a shared
power of two and a block of integer or floating-point codes. We study its
MXINT8 encoder. We characterize exactly when the largest absolute input
alone guarantees that the usual scale minimizes squared reconstruction error. In units of the default
quantization step, the interval is $[1603/24,255/2]$ for the full signed
range and $[663/10,255/2]$ for the symmetric range, with one-sided rules
at the exponent limits. Outside this interval at most one neighbour can
improve on the default. Thus two loss evaluations suffice to optimize over
255 finite scales and every legal payload. The result includes ties,
saturation and zero blocks. Our Lean extension proves both endpoints
necessary and preserves every byte of the library optimizer's output. For variable block lengths, we also prove the
sharp limits of the original three-scale rule, 16,385 entries for the
full range and 16,639 for the symmetric range. An independent integer
enumeration checks 6,144 block and range pairs at length 32. On
a public checkpoint with two groupings of the same weights, the test
skips the comparison on more than 93 percent of the blocks.
\end{abstract}
\maketitle

\section{Introduction}

Consider the three numbers $1,1/128,1/128$, followed by 29 zeros.
In an MXINT8 block with shared scale $1$, the spacing is $1/64$.
The largest number is represented exactly, and rounding to nearest even
annihilates the other two. Halving the scale brings both small numbers
onto the grid. It also forces the largest number down to $127/128$.
The second choice cuts the sum of squared errors in half.

A scale rule based on the largest magnitude has an appealing implementation.
One pass over the block finds the magnitude, and its leading bit gives a
power of two. The example shows why one might then search nearby scales.
It leaves two questions. How far away can a better scale be? When can one
stop immediately after reading the maximum?

We answer both questions for the integer member of the OCP family of
microscaling formats~\cite{ocp,rouhani}. For a nonzero block with peak
$M$, let $S$ be the largest power of two at most $M$, clamped to the
finite scale interval. Put $d=S/64$ and $m=M/d$. In the interior of
the exponent range, $64\le m<128$. Write $C=128$ when the legal
coefficients run from $-128$ to $127$, and $C=127$ when they run from
$-127$ to $127$.

\begin{theorem}[Peak criterion, interior form]\label{thm:intro}
Suppose that the scales $S/2$ and $2S$ are available. Among all
32-element blocks of peak $M>0$, every block has an optimal encoding at
$S$ if and only if
\[
             L_C\le m\le \frac{255}{2},\qquad
       L_{128}=\frac{1603}{24},\quad L_{127}=\frac{663}{10}.
\]
Compare $S$ with $S/2$ below this interval and with $2S$ above it.
\end{theorem}

Here optimality refers to the sum of squared reconstruction errors for
the block itself. Even in the two outer intervals many blocks retain the
default. The quantifier over \emph{every} block makes the stopping test
possible. A single large negative entry and 31 half-steps give the
lower obstruction. A single positive entry gives the upper one.
The asymmetry between the two ends is a consequence of the finite
signed alphabet.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.172cm,y=1cm,font=\small]
  \foreach \y/\cut/\c in {1.1/2.791667/128,0.25/2.3/127}{
    \node[anchor=east] at (-.8,\y) {$C=\c$};
    \fill[rust!65] (0,\y-.17) rectangle (\cut,\y+.17);
    \fill[ocean!20] (\cut,\y-.17) rectangle (63.5,\y+.17);
    \fill[ink] (63.5,\y-.17) rectangle (64,\y+.17);
    \draw[ink] (0,\y-.17) rectangle (64,\y+.17);
    \node[ink] at (33,\y) {default is optimal for every block};
    \draw[ink] (\cut,\y-.2)--(\cut,\y+.2);
  }
  \draw[ink,thin] (0,-.16)--(64,-.16);
  \foreach \x/\m in {0/64,16/80,32/96,48/112,64/128}
    {\draw (\x,-.16)--(\x,-.26) node[below] {$\m$};}
  \node at (32,-1) {peak in default steps};
  \draw[arr] (13,1.76) node[right] {compare with half} --(1.5,1.27);
  \draw[arr] (53,1.76) node[left] {compare with double} --(63.75,1.27);
\end{tikzpicture}
\caption{The two intervals of uncertainty. The narrow interval on the
right has width half a step in both profiles. Endpoint decisions are
given in Theorem~\ref{thm:all}.}\label{fig:cuts}
\end{figure}

In \href{\githome/lean-microscaling/tree/c7a25c9a7d8365453bc904ad194d8243eb923480}{\texttt{lean-microscaling}},
the stored block type records enough information to verify an encoder
once and change its search procedure later. The published optimizer
already proves that three candidate scales suffice. We exploit its
interface in two ways. First, a new search agrees with that optimizer
on every scale byte, so its packing and round-trip results still apply.
Second, we vary the number of lanes in the mathematical search to
determine the exact point at which its proof obligation fails.
The new search and the length proof are in the accompanying Lean files.
Figure~\ref{fig:cuts} shows how much of one exponent interval the test
covers. The width of a region in the figure says nothing by itself about
the distribution of peaks in a trained model.

\subsection{Related work}
Rouhani et al.~\cite{microexponents,rouhani} study the benefit of
sharing exponents over short groups and describe number formats for
training and inference. The OCP specification gives the integer
representation and a family of conversion rules~\cite[\S\S5.3.4,5.4.1,6.3]{ocp}.
The two permitted exponent adjustments in the basic rule are useful
baselines. The finer scale in the opening example lies outside this pair.
We optimize over legal encoded values and keep this distinction explicit.

Soloveychik et al.~\cite{soloveychik} derive bounds for dot-product errors
in probabilistic models and study the effect of changing the block size.
In our stopping test the block length is fixed. The other 31 entries
can be chosen adversarially once the peak is known. Their joint contribution
determines the constant in the lower cut.
Sharify et al.~\cite{sharify} and Zhang et al.~\cite{zhang} investigate
post-training methods and model accuracy under microscaling.
Our objective is local enough to admit a global certificate for every input.

The closest algorithmic comparison is ScaleSearch~\cite{scale}.
Gupta et al.\ evaluate nearby representable scales for a block, studying,
among other cases, floating-point scales with mantissa bits and MX
floating-point payloads. The empirical distribution of winning offsets
is important for implementing a short search. Here we can exclude
offsets by inequalities between exact losses. Two features of MXINT8
permit this argument. The unbounded coefficient grids are nested, and
the largest magnitude lost by passing to the finer grid can be
calculated exactly. The argument would require new bounds for a
nonuniform element alphabet.

There is a second way to separate the variables. Beacon~\cite[Prop.~2.1]{beacon}
gives the optimal real scale for a chosen coefficient vector under
a calibration loss. Here we optimize the coefficients for each discrete
scale and then compare all feasible scale--coefficient pairs. The
restriction to powers of two makes the lattice comparison possible.

The use of an integer reference for finite arithmetic has precedents
in formal libraries such as Flocq~\cite{flocq}. Vinayakumar~\cite{scaleplace}
also uses integer arithmetic for an MX problem, namely the placement of
scales in an MXFP4 reduction with binary32 intermediate rounding.
We choose a scale before any reduction. Our error certificate does not
prescribe where a later kernel may round.

\section{Representation and objective}\label{sec:rep}

Let $\mathcal S=\{2^e:-127\le e\le127,\ e\in\Z\}$.
A finite UE8M0 byte $b\in\{0,\ldots,254\}$ represents $2^{b-127}$.
The remaining byte is excluded. For $T\in\mathcal S$ write
$d_T=T/64$ and $Q_C=[-C,127]\cap\Z$. A payload is a vector
$q\in Q_C^{32}$. Its decoded value at coordinate $i$ is $d_Tq_i$.
Both signed ranges occur in the specification. The symmetric convention
leaves the byte encoding $-128$ unused.

For $x=(x_1,\ldots,x_{32})$ define
\begin{align}
 F_T(x,q)&=\sum_{i=1}^{32}(x_i-d_Tq_i)^2,\\
 e_T(u)&=\min_{z\in Q_C}|u-d_Tz|,\qquad
 \sse_T(x)=\sum_i e_T(x_i)^2.\label{eq:loss}
\end{align}
All comparisons are exact. Rounding to nearest with ties to even, followed
by clipping to $Q_C$, gives a minimizer at a prescribed scale. Indeed a
nearest integer is optimal on the infinite lattice. If that integer is
outside the interval, the nearest endpoint is optimal by monotonicity on
either side of $u$. The separability of \eqref{eq:loss} now gives
$\sse_T(x)=\min_q F_T(x,q)$.

\subsection{Integer model}
The Lean inputs are signed integer ticks of size $2^{-149}$.
Every finite binary32 value is an integral number of these ticks, and
the formal model accepts arbitrary integers. For scale byte $b$ the
step and half-step in ticks are
\[
                 D_b=2^{b+16},\qquad H_b=2^{b+15}.
\]
Hence no rational approximation is necessary even at the finest scale.
Euclidean division of an input tick count by $D_b$ gives a nonnegative
remainder. At a midpoint the parity of the lower integer selects the
rounded coefficient, also for negative inputs. The typed coefficient
carries its range proof. The packing function converts it to a byte
and the decoder recovers the signed value.

We use real units in the argument below. The same inequalities in
ticks follow by multiplying errors by $2^{149}$ and losses by $2^{298}$.
The quantified input type of the computer-checked theorems is
$\Z^{32}$ in ticks. Where we use a witness of peak $M$, its entries
are ticks whenever $M$ is.

\subsection{Three distinguished scales}
For a nonzero peak $M=\max_i|x_i|$, put $a=\lfloor\log_2 M\rfloor$
and let $c(k)=\max(-127,\min(k,127))$. Define
\[
 S=2^{c(a)},\qquad U=2^{c(a+1)},\qquad
 D=2^{\max(-127,c(a)-1)}.
\]
For $M=0$ set $S=U=1$ and $D=1/2$.
We use $d=d_S$ throughout. The adjustment for $U$ is applied
\emph{before} clamping. For instance, if $a=-129$ the two adjusted
choices coincide at the finest scale. The scale $D$ is the predecessor
of the stored default byte, with saturated subtraction.

At equal loss the original implementation prefers $S$ to $U$, and
both to $D$. This convention matters for serialization. Two exact
representations of the same block can use different scale bytes.

\subsection{Reading the encoder through its public interface}\label{sec:mxapi}
The library covers five floating-point profiles and two signed ranges
of MXINT8. It has separate paths for decoding binary32 words, controlling
arithmetic error and reasoning about the layout of stored blocks. For
the opening example we can enter directly at the integer interface
in Lean~4~\cite{lean}. Multiplication by $2^{149}$ sends $1/128$ to
$2^{142}$. Listing~\ref{lst:scale} evaluates the first four bytes.
\begin{lstlisting}[float=htbp,caption={Inspecting the first four bytes (\texttt{ScaleClient.lean})},label={lst:scale}]
import Microscaling.INT8.Optimize
open MX MX.INT8

def sample : Block Int := fun i =>
  if i.val = 0 then 2^149 else if i.val < 3 then 2^142 else 0

def outBlock := optimize .full sample

theorem firstBytes :
    (outBlock.scale.val, (outBlock.data 0).val,
     (outBlock.data 1).val, (outBlock.data 2).val) =
    (126, 127, 1, 1) := by decide +kernel
\end{lstlisting}
The first number is the scale byte, so $126$ means $S/2=1/2$.
The remaining numbers are the first three lane bytes. The proof
evaluates the published encoder inside the kernel. The user supplies
neither a list length proof nor a bound on the magnitude of an input.
\code{Block Int} is a function on $\mathrm{Fin}\,32$, and an input can
be any integer in ticks. When the input is an array of raw words,
a caller must first check the special values and convert the finite
words to ticks. The experiment in Section~\ref{sec:experiments}
takes that path.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[font=\small]
  \node[box,text width=24mm] (r) at (0,0) {\mxsrc{Rounding}{Rounding}\\one lane};
  \node[box,text width=24mm] (b) at (3.8,0) {\mxsrc{Block}{Block}\\adjustments};
  \node[box,text width=26mm] (p) at (7.6,0) {\mxsrc{Packed}{Packed}\\legal bytes};
  \node[box,text width=26mm] (o) at (11.4,0) {\mxsrc{Optimize}{Optimize}\\scale choice};
  \node[box,text width=26mm,fill=ocean!7] (c) at (7.6,-1.8) {\code{ScreenClient}\\new encoder};
  \node[box,text width=26mm,fill=ocean!7] (s) at (11.4,-1.8) {\code{Peak}\\stopping rule};
  \draw[arr] (r)--(b);
  \draw[arr] (b)--(p);
  \draw[arr] (p)--(o);
  \draw[arr] (p)--(c);
  \draw[arr] (o)--(s);
  \draw[arr] (s)--(c);
  \node[anchor=west,align=left,font=\footnotesize] at (-1.3,-1.8)
    {The public path supplies the byte format.\\
     Both selectors feed the same packer.};
\end{tikzpicture}
\caption{Selected dependencies in \code{Microscaling.INT8}. An arrow
points from a component to one that uses it, possibly through other
modules. Shading marks the extension supplied here.}
\label{fig:mxapi}
\end{figure}

The important design choice in Figure~\ref{fig:mxapi} is where to put
invalid inputs. In \mxsrc{Format}{Format}, a \code{Coeff r} carries
a signed integer and the proof that it fits range \code{r}. In
\mxsrc{Packed}{Packed}, the data are bytes, together with a proof that
every lane decodes. Bytes arriving from a file cross this boundary at
\mxsrc{Packed}{parse?}. Its theorem \mxsrc{Packed}{parse_iff} rules out
scale byte 255 in both profiles and lane byte 128 only in the symmetric
one. An encoder instead uses \code{pack} on typed coefficients.
The decoder proof then follows from \mxsrc{Packed}{get_pack}.
This choice lets clients work with either signed values or byte
arrays without repeating a range argument at every read.

There are also separate interfaces for two common optimization
questions. \mxsrc{Optimal}{best_optimal} compares both choices of
the adjustment bit. An application constrained to those adjustments
can use \mxsrc{Packed}{compress} with \code{best}. The example above
uses the larger admissible set in \mxsrc{Optimize}{optimize}. This
distinction is observable even at three nonzero lanes. At $S=1$,
neither adjustment gives the byte 126 in the example. We next ask
why the predecessor is the only additional candidate needed.

\section{Why the search is local}

For completeness we give the three-candidate argument underlying
the library. It provides a useful separation between two kinds of
loss comparisons. On the coarse side we compare each coordinate.
On the fine side a single coordinate pays for the entire block.

\begin{lemma}[Coarse grids]\label{lem:coarse}
If $T>S$, then $\sse_U(x)\le F_T(x,q)$ for every legal $q$.
\end{lemma}
\begin{proof}
The assertion for the zero block is immediate. The existence of a
coarser scale implies $S<2^{127}$. Thus $M<U$ for nonzero inputs,
including the case where clamping at the lower endpoint has increased $U$.
At $U$ a nearest unbounded coefficient has magnitude at most $64$.
It is legal in either range. Since $U\le T$ and $T/U$ is an integer,
every reconstructed coordinate at $T$ is on the unbounded grid at $U$.
The coordinatewise nearest distances at $U$ give the claim.
\end{proof}

\begin{lemma}[Distant fine grids]\label{lem:far}
Suppose $M>0$ and $T\le S/4$. Then $\sse_S(x)< F_T(x,q)$ for every
legal $q$.
\end{lemma}
\begin{proof}
The existence of $T$ rules out lower clamping at $S$. Thus $M\ge64d$.
Every reconstruction at $T$ has magnitude at most $32d$. At a peak
coordinate the default can use $64d$ with the correct sign, so it
reduces the absolute error by at least $32d$. The resulting squared
gain is at least $1024d^2$.

For any coordinate inside the default range the squared loss at $S$
is at most $d^2/4$. Outside the range, the nearest default endpoint
is at least as close as any possible reconstruction at $T$.
Consequently the other coordinates together can cost at most
$31d^2/4$ on returning to $S$. This is strictly less than the gain.
\end{proof}

\begin{theorem}[Three candidates]\label{thm:three}
For either range and every block,
\[
    \min_{T\in\mathcal S,\ q\in Q_C^{32}} F_T(x,q)
          =\min\{\sse_D(x),\sse_S(x),\sse_U(x)\}.
\]
\end{theorem}
\begin{proof}
For $M=0$ the right side is zero. Otherwise the preceding lemmas
dispose of every scale except $S$ and its immediate predecessor.
Each right-hand value is attained.
\end{proof}

The proof in \mxsrc{ScaleSearch}{finer_worse} allows a looser bound
$d^2$ at each ordinary coordinate. The spare factor is harmless for
distant scales. The exact half-step bound will matter for the
immediate predecessor.

\section{An exact stopping rule}\label{sec:sharp}

Call a peak $M$ \emph{uniformly safe} if for every block of that peak
the default scale $S$ attains the global minimum. This definition admits
ties. For fixed $M$, both $S$ and the candidates against which we test it
are fixed, while all coordinates and their signs are free.

\subsection{When a coarser grid helps}
For $|u|\le127.5d$, a nearest point on the unbounded default grid
can be chosen inside $[-127d,127d]$. This holds at the two outer
midpoints as an assertion about distance, independently of the tie rule.
It follows that $\sse_S\le\sse_U$ whenever $m\le127.5$.
If $m>127.5$ and $S<2^{127}$, the one-coordinate block
$(M,0,\ldots,0)$ is a counterexample. The default clips at $127d$
and scale $2S$ can represent $128d$ using coefficient $64$.
The latter point is strictly closer. When $S=2^{127}$ the competitor
does not exist.

\subsection{The cost of fitting the peak}
Assume $D=S/2$ and $M>0$, so $m\ge64$. Write $b=C/2$.
Every coordinate on the finer grid has magnitude at most $bd$.
For $j\in\{0,\ldots,127\}$ the default can always use $\pm jd$.
At a peak coordinate the squared loss at $D$ minus that at $S$ is
therefore at least
\begin{equation}\label{eq:affine}
 d^2\big((m-b)^2-(m-j)^2\big)
       =d^2 (j-b)(2m-j-b).
\end{equation}
The estimate holds for either sign, including beyond the largest finite
binary32 magnitude. For every other coordinate the fine grid can save
at most $d^2/4$, by the endpoint argument in Lemma~\ref{lem:far}.

Choose the coefficient $j$ in Table~\ref{tab:lower}.
The two affine functions in that table reach $31/4$ precisely at
the claimed lower cuts. Since their slopes are positive we obtain
$\sse_S\le\sse_D$ for $m\ge L_C$. The calculation explains why the
extra negative coefficient affects the \emph{lower} cut even when
the eventual user is free to select the sign of the largest input.

\begin{table}[t]
\caption{Peak savings at the two thresholds. Losses are divided by $d^2$.
The last column is the test in ticks with $P=M2^{149}$ and $H=d2^{148}$.}
\label{tab:lower}
\centering
\begin{tabular}{rrrrrl}
\toprule
$C$ & $b$ & $j$ & $(j-b)(2m-j-b)$ & $L_C$ & Integer test\\
\midrule
128 &64 &67& $6m-393$ & $1603/24$ & $12P\ge1603H$\\
127 &63.5 &66& $5m-323.75$ & $663/10$ & $10P\ge1326H$\\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}[Sharpness of the lower cut]\label{lem:spike}
If $D=S/2$, $M>0$ and $m<L_C$, the block
\begin{equation}\label{eq:spike}
                x=(-M,d/2,\ldots,d/2)
\end{equation}
has $\sse_D(x)<\sse_S(x)$.
\end{lemma}
\begin{proof}
At $D$ use coefficient $-C$ for the first coordinate and coefficient
one elsewhere. The loss is $(m-b)^2d^2$. The last 31 coordinates
at $S$ alone cost $31d^2/4$. If $m\le b+5/2$, then
$(m-b)^2\le25/4<31/4$, as required. In the remaining interval
$b+5/2<m<L_C$ the nearest default coefficient to $-m$ is exactly
$-j$ from Table~\ref{tab:lower}. For the full range this interval
lies between $66.5$ and $67$, and for the symmetric range between
$66$ and $66.5$. Thus the difference of the first-coordinate losses
equals \eqref{eq:affine}. It is strictly less than $31d^2/4$.
\end{proof}

\begin{theorem}[All finite scales]\label{thm:all}
A peak is uniformly safe exactly when the following two conditions both hold.
\begin{align}
   & M=0\quad\text{or}\quad S=2^{-127}\quad\text{or}\quad m\ge L_C,
       \label{eq:left}\\
   & S=2^{127}\quad\text{or}\quad m\le255/2. \label{eq:right}
\end{align}
The minimizer selected with the tie convention of Section~\ref{sec:rep}
is $S$ if both hold. If \eqref{eq:left} fails, choose the better of
$S,D$. If \eqref{eq:right} fails, choose the better of $S,U$.
These two failures cannot occur together.
\end{theorem}
\begin{proof}
At the lower clamp $D=S$, and at the upper clamp $U=S$.
Zero has zero default loss. For positive peaks the two exclusions just
proved, together with Theorem~\ref{thm:three}, imply sufficiency.
Lemma~\ref{lem:spike} and the positive one-coordinate block establish
necessity. The inequalities $L_C<255/2$ give disjoint failure regions.
In each comparison the omitted competitor has loss at least the default
loss. Choosing the default on equality thus implements the stated
tie convention.
\end{proof}

\begin{remark}
For integer ticks the lower threshold need not itself be a grid point.
The inequalities in Table~\ref{tab:lower} compare integers directly.
They characterize all admissible peaks without rounding an endpoint.
A finer condition is possible if the peak sign or more of the block is
known. The negative and positive witnesses above explain the information
lost when one retains just the unsigned maximum.
\end{remark}

\subsection{How much information is missing?}
One might ask if the peak alone can always tell us the winning scale.
Take $M=1$, so $d=1/64$. The block in the introduction prefers $S/2$.
The block $(1,1/64,0,\ldots,0)$ is exact at $S$. Its positive peak
prevents exactness on a finer grid, and its second coordinate prevents
exactness on a coarser grid. Even the peak together with its sign is
insufficient. At the upper end of the binade, let $M=511/256$.
The block with just this entry and $1/32$ prefers $2S$. Replacing
$1/32$ by $1/64$ forces a loss of at least $(1/64)^2$ at $2S$,
while the default incurs only $(3/256)^2$.
Theorem~\ref{thm:all} identifies the peaks where this extra inspection of
the block can be avoided uniformly.

\section{Sharp length limits for the three candidates}\label{sec:length}

The standard specifies 32 entries. To see how the alphabet controls
the search, allow an arbitrary block length $n$ while leaving the scale
set and the elements unchanged. Consider the original three candidates
$D,S,U$, before applying the stopping rule. The two signed alphabets
have different limits.

\begin{theorem}[Maximum length]\label{prop:length}
For every block of length $n$, the best of $D,S,U$ attains the global
minimum if and only if the length satisfies
\[
 \begin{array}{c|cc}
    & C=128 & C=127\\ \hline
    \text{admissible lengths}& n\le16{,}385 & n\le16{,}639.
 \end{array}
\]
Here the equivalence is between the length bound and the universal
property at that length. It is formalized as
\code{Length.three_iff} in \code{anc/Length.lean}.
\end{theorem}

\begin{proof}
Consider any available $T\le S/4$. Coarser scales are covered by
Lemma~\ref{lem:coarse}, and the zero block is immediate.
Use $h=d/4$ as the unit of length and $h^2$ as the unit of loss.
The peak in these units is $p\ge256$. Write $A,B,F$ for the respective
per-coordinate distances at $S,D,T$ in the new units. The three
unbounded grids have steps $4,2,\delta$ with $\delta\le1$.
Every legal reconstruction at $T$ has magnitude at most 128.
Outside $[-128,128]$ both $S$ and $D$ can match the nearer endpoint
of this interval. Hence $A,B\le F$ there. Inside, $A\le2$ and
$B\le1$.

\emph{First comparison.}
In particular $B^2-F^2\le1$ on every coordinate. At a peak, let
$a$ be the largest coefficient magnitude with the sign of the peak,
either 127 or 128. We have
\begin{equation}\label{eq:gainLength}
 F^2-B^2\ \ge\ (p-a)^2-(p-2a)^2
   \ \ge\ \begin{cases}16{,}384 & a=128,\\16{,}637 & a=127.\end{cases}
\end{equation}
The second inequality evaluates an increasing affine function at
$p=256$. Thus the full range is settled for $n-1\le16{,}384$.
If $\delta\le1/2$, we can use $F\ge p-64$ and $B\le p-254$
at the peak, gaining at least $192^2-2^2$. This disposes of such
scales for both claimed lengths.

\emph{One more entry in the symmetric range.}
It remains to gain one unit over the second line
of~\eqref{eq:gainLength} when $T=S/4$ and $C=127$. On this grid
\begin{equation}\label{eq:mix}
                  \frac{A^2+3B^2}{4}-F^2\le1
\end{equation}
holds coordinatewise. It suffices to consider an input inside
$[-128,128]$ with $1\le A\le2$. From a nearest multiple of 4 move
two units toward the input. This gives a legal predecessor point
and $B\le2-A$. The distance between the multiple of 4 and the
reconstruction at $T$ is an integer. If it is at most 1 then
$F\ge A-1$, and otherwise $F\ge2-A$. Substitution bounds the left
side of~\eqref{eq:mix} by $2-A$ in the first case and $A-1$ in the
second.

At the peak, $A\le p-256$, $B\le p-254$ and $F\ge p-127$.
Thus
\[
     F^2-\frac{A^2+3B^2}{4}\ \ge\
     (p-127)^2-\frac{(p-256)^2+3(p-254)^2}{4}
     \ \ge\ 16{,}638 .
\]
Summing~\eqref{eq:mix} over the other $n-1$ coordinates shows that
the weighted average of the two total losses is at most the loss at
$T$ whenever $n\le16{,}639$. At least one of the two losses is no
larger than their average. We use the same weight on every coordinate,
so this is a comparison of whole blocks.

\emph{Sharpness.}
Choose $S=1$. In the full range take $-256h$ followed by $n-1$
copies of $h$. In the symmetric range take $-256h,2h$ followed by
$n-2$ copies of $h$. The losses, still divided by $h^2$, are
\[
\begin{array}{l|rrrr}
 &S/4 &D&S&U\\ \hline
 \text{full}& 16{,}384 & n-1&n-1&n-1\\
 \text{symmetric}& 16{,}641 & n+2&n+2&n+2 .
\end{array}
\]
In the second row the predecessor loses four units at the peak
and is exact at $2h$. Both other candidates fit the peak and lose
four units at $2h$. The quarter grid wins strictly as soon as the
corresponding bound is exceeded.
\end{proof}

The length result concerns the underlying search. The stopping
thresholds in Section~\ref{sec:sharp} depend on the number of
nonpeak coordinates and remain specific to length 32.

\section{Extending the encoder in Lean}

The separation between integer values, stored bytes and executable
search is particularly useful at the two exponent limits.
It is easy to replace the adjusted scale by a saturated increment of the
default byte. Those implementations differ when the requested exponent
is too small. We retain the library's two original functions throughout.

\subsection{Proof dependencies}
Figure~\ref{fig:proof} displays two independent uses of the old optimum
theorem. The positive result in the upper row is a refinement proof. The
sharpness result in the lower row uses explicit payloads as witnesses,
so a comparison of two implementations could not replace it.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[node distance=7mm and 7mm]
  \node[box,text width=31mm] (a) at (0,0) {three-scale search\\\code{global_optimal}};
  \node[box,text width=34mm] (b) at (5,0) {two exclusions\\\code{screened_eq}};
  \node[box,text width=34mm] (c) at (10,0) {reduced search\\\code{screened_optimal}};
  \node[box,text width=31mm] (d) at (0,-1.8) {negative peak\\\code{fine_witness}};
  \node[box,text width=34mm] (e) at (5,-1.8) {positive peak\\\code{coarse_witness}};
  \node[box,text width=34mm,fill=ocean!8] (f) at (10,-1.8) {sharp interval\\\code{uniform_iff}};
  \draw[arr] (b)--(c);
  \draw[arr] (a.north)--++(0,.45)-|(c.north);
  \draw[arr] (e)--(f);
  \draw[arr] (d.south)--++(0,-.45)-|(f.south);
  \draw[arr] (a.south)--++(0,-.39)-|([xshift=-7mm]f.north);
  \draw[arr] (b.south)--++(0,-.24)-|([xshift=7mm]f.north);
\end{tikzpicture}
\caption{Arguments used by the two main results. Both use the exclusions
proved for the reduced selector. The witnesses enter only the converse.}
\label{fig:proof}
\end{figure}

The type \code{Block Int} is a function from \code{Fin 32} to integers.
The theorem \mxsrc{Rounding}{rne} compares a rounded coefficient against
an arbitrary competitor. The library's
\mxsrc{Optimize}{global_optimal} lifts this comparison to an arbitrary
scale and arbitrary typed payload. In particular, the outer quantifier
over payloads has not been replaced by a loop over scales with a fixed
rounding convention.

The supplement \code{anc/Peak.lean} defines \code{screened} and proves
the following statements in the namespace \code{MX.INT8.Screen}.
We use mathematical glyphs for Lean's arrows.
\begin{lstlisting}
theorem screened_eq (r : IntRange) (xs : Block Int) :
    screened r xs = optimalScale r xs

theorem screened_optimal (r : IntRange) (xs : Block Int)
    (s : Scale) (qs : Block (Coeff r)) :
    lossAt r (screened r xs) xs $\le$ squaredError xs s qs
\end{lstlisting}
The second proof rewrites the scale argument of \code{lossAt} using \code{screened_eq} and applies the original theorem.

\subsection{Changing a selector without changing the format}
A selector returning a minimum could choose a different minimizer on
a tie. For instance, zero admits 255 scale bytes. A consumer that
compares serialized blocks would notice such a change even if it
could decode both representations to zero. The following extension
uses the stronger equality. \code{Peak} imports the library module of
Section~\ref{sec:mxapi}. The definitions in Listing~\ref{lst:screen}
are new.
\begin{lstlisting}[float=htbp,caption={A new selector with the same byte representation (\texttt{ScreenClient.lean})},label={lst:screen}]
import Peak
open MX MX.INT8 MX.INT8.Screen

def encodeFast (r : IntRange) (xs : Block Int) : Packed r :=
  let s := screened r xs
  pack s fun i => round r s (xs i)

theorem sameBytes (r : IntRange) (xs : Block Int) :
    encodeFast r xs = optimize r xs := by
  unfold encodeFast optimize
  rw [screened_eq]

theorem readBack {r : IntRange} (p : Packed r) :
    (encodeFast r p.values).values = p.values := by
  rw [sameBytes, optimize_roundtrip]
\end{lstlisting}
The \code{let} binds one scale for all lanes. After unfolding just
the two encoders, the first rewrite makes the calls to \code{pack}
identical. The second theorem uses the existing
\mxsrc{Optimize}{optimize_roundtrip} without unfolding rounding or
byte decoding. Its conclusion concerns the decoded values of an
arbitrary input block. An encoder is free to canonicalize the input.
The stronger equality \code{sameBytes} compares the outputs of two
specific encoders on the same input.

This gives a test for future replacements. If a kernel is to produce
the same bytes, it suffices to establish the equality of its scale
choice and agreement of its rounding at that scale. A client interested
only in minimum loss can instead prove a bound like
\code{screened_optimal}. The two contracts permit different choices
at equal loss.

\subsection{Where the proof uses 32}
The arithmetic lemma \code{difference} clears denominators in
\eqref{eq:affine}. The two cases reduce to multiplying a linear inequality
from Table~\ref{tab:lower} by the nonnegative integer $H$. The lemma
\code{saving} converts that calculation into an inequality of natural
squared errors using a signed coefficient of the same sign as the peak.
The step that combines this with ordinary coordinates is worth making
explicit. If $f_i$ and $g_i$ are the default and fine losses, then
\[
     f_i\le g_i+B\quad\text{for every }i,\qquad
     f_j+31B\le g_j\quad\text{for a peak index }j,
     \qquad B=H^2.
\]
An induction over a list $I$ proves the sum bound with allowance
$|I|B$ and, when $j\in I$, the stronger bound with $32B$ added to the
left. The latter is stable under adjoining another element, even when
it is the peak itself. Applying it to \code{List.finRange 32} cancels
the two occurrences of $32B$. This formulation avoids subtraction
truncated at zero and avoids reordering the block to put the maximum
first.

For necessity, \code{spike} places one distinguished value at index
zero. Unfolding the finite index list once leaves a constant sum over
31 entries. The proof supplies a legal competing payload directly.
For the lower cut it uses $-C$ and 1. For the upper cut it uses 64
and 0. The conclusion of \code{uniform_iff} is an equivalence,
quantifying over all blocks with the prescribed peak and all
scale--payload competitors. Neither direction requires an upper bound
on the number of bits in an input tick count. Finally,
\code{stop_iff} connects that mathematical criterion to the exact
branch taken by the executable. A zero block and both exponent
clamps are included.
\begin{lstlisting}
theorem stop_iff (r : IntRange) (p : Nat) :
    plan r p = .stop $\leftrightarrow$ Uniform r p
\end{lstlisting}

\section{Exact enumeration}\label{sec:experiments}

The proof uses no statistical assumptions. To test the correspondence
between its integer units, the compiled program and a separate calculation,
we compare three quantities on every input. These are the minimum
loss over all 255 scales, the selected scale and loss from the original
compiled Lean optimizer, and the result of a separate implementation
of the reduced search. The reference code uses integer division and
clips the two possible signed ranges independently. It may break a
coefficient tie either way because it compares squared losses. It
uses the stated priority for scale ties.

\begin{table}[ht]
\caption{Three blocks with unique global minimizers. All unspecified
coordinates are zero. The entries are $2^{16}\sse_T$ and agree across
both profiles.}\label{tab:three}
\centering
\begin{tabular}{lrrr}
\toprule
Nonzero coordinates & $T=1/2$ & $T=1$ & $T=2$\\
\midrule
$1,\ 1/128,\ 1/128$ & \textbf{4}&8&8\\
$127/64$ &64,516&\textbf{0}&16\\
$511/256,\ 1/32$ &66,049&9&\textbf{1}\\
\bottomrule
\end{tabular}
\end{table}

The three small examples in Table~\ref{tab:three} are useful regression
tests. For the last block $1/32$ is exact at scale 2 but excludes a tie
with scale 4 or any larger scale. The exact enumeration tests uniqueness
against all scales. These examples show why discarding any \emph{fixed}
one of the three candidates fails. The selector discards candidates
as a function of the data.

\subsection{A sweep through one binade}
Take integers $1024\le j\le2047$. Store inputs in units of $1/1024$,
so the default step is 16 units. For each $j$ we use the following
three vectors in these units.
\begin{enumerate}
\item The positive vector has first entry $j$ and 31 zero entries.
\item The negative vector has first entry $-j$ and 31 entries equal to 8.
\item The mixed vector has first entry $(-1)^{j+1}j$. For $1\le i\le31$
the remaining entries are
\[
           ((997i^2+137ji+73)\bmod(2j+1))-j .
\]
\end{enumerate}
The first two families target the proofs of necessity. The last
gives a reproducible range of remainders and signs at every peak.
These are designed cases, without a claim about the distribution of
weights or activations encountered in practice.

\begin{table}[ht]
\caption{Selected exponent offsets in the sweep. Each row accounts for
1,024 blocks. The same three families are used for each range.}
\label{tab:sweep}
\centering
\begin{tabular}{llrrr}
\toprule
Range & Family & $-1$ & $0$ & $+1$\\
\midrule
Full & positive &0&1,017&7\\
     & negative &45&979&0\\
     & mixed &17&1,007&0\\
\addlinespace
Symmetric & positive &0&1,017&7\\
     & negative &37&980&7\\
     & mixed &13&1,011&0\\
\bottomrule
\end{tabular}
\end{table}

For example, in the negative family with the full range, $-128$
at scale 1 is available. Moving to 2 cannot improve the peak and
does nothing for the 31 half-steps. The symmetric range loses the
negative endpoint, so the last seven peaks prefer 2.
This gives a direct check of the asymmetry in Table~\ref{tab:sweep}.

\subsection{Cost}
Counting complete evaluations of \eqref{eq:loss}, the original
three-candidate comparison uses $9,216$ per range on this sweep.
In the full range, $2,916$ of $3,072$ blocks can be decided from
the peak. The reduced rule uses $2(135+21)=312$ evaluations.
In the symmetric range it decides $2,940$ blocks immediately and uses
$2(111+21)=264$ evaluations. The reference enumerator evaluates
$783,360$ scale losses per range. All comparisons agreed.
These counts concern scale selection only. The encoder still computes
a maximum and writes 32 coefficients. In particular the ratio of
loss counts is not an estimate of hardware speedup. A vector
implementation that evaluates both neighbours in parallel could have
a different cost model from a scalar implementation with branches.

\subsection{A trained network under two block layouts}
How often does the stopping test avoid a comparison on nonsynthetic data?
We used all 20 convolution kernels and the final matrix from a public
ResNet-18 checkpoint~\cite{resnet}. These 21 binary32 tensors contain
11,678,912 entries. For each tensor, take the first dimension as rows
and flatten the remaining dimensions into columns. Read the matrix
either in stored row-major order or in row-major order after transposing
it. Group consecutive entries in blocks of 32, restarting at each tensor.
All tensor lengths divide evenly into blocks. The two experiments
therefore use identical scalar data with different neighbours.

\begin{table}[ht]
\caption{Trained weights. Each row has 364,966 blocks. The two middle
columns count comparisons with each neighbour. The last column is
the percentage reduction in aggregate squared error from optimizing
the scale instead of always using $S$.}
\label{tab:trained}
\centering\small
\begin{tabular}{@{}llrrrrr@{}}
\toprule
Order & Range & Stop & Test $D$ & Test $U$ & Choose $D$ & Gain (\%) \\
\midrule
Stored & Full & 340,296 & 22,578 & 2,092 & 9,612 & 2.27\\
       & Symmetric & 344,159 & 18,715 & 2,092 & 7,238 & 1.48\\
Transposed & Full & 340,755 & 22,091 & 2,120 & 9,473 & 2.31\\
           & Symmetric & 344,545 & 18,301 & 2,120 & 7,231 & 1.52\\
\bottomrule
\end{tabular}
\end{table}

The compiled Lean program decoded the finite binary32 words into ticks
and checked the selected scale against \code{optimalScale} for every
block in each profile. A separate integer calculation reproduced all
the counts and the exact loss totals. The test stopped on 93.24 to
94.40 percent of the blocks (Table~\ref{tab:trained}). The upper test
fired over two thousand times per row, yet $U$ never won. The limit on
peak information in Section~\ref{sec:sharp} explains why we still need
that branch. An encoder that always omitted $U$ would be correct on
this checkpoint and fail on the last block of Table~\ref{tab:three}.

The layout effect is substantial even when the frequencies in the table
look similar. With the full range, the total loss at $S$ in stored order
was $45.15$. After transposing, even the \emph{optimized} loss was
$47.13$. A grouping decision can therefore outweigh the gain from
selecting a better exponent. These measurements concern reconstruction
of the weights. They give no estimate of inference accuracy.

\subsection{Does screening save time in the Lean implementation?}
The three-scale optimizer also serves as a specification. A direct
comparison with it might credit the stopping rule for savings obtained
simply by sharing the peak and scale arguments. We therefore measured a
third implementation, \code{cached} in \code{anc/Timing.lean}. It binds
the peak once and passes explicit scales to \code{lossAt} for all three
candidates. Both its scale and its packed result agree with the original
by definitional equality. The screened variant uses the same loss
primitive and the proved rule to skip candidates.

\begin{table}[ht]
\centering
\caption{Seconds per pass over 21,469 stored blocks, full range. Each
entry summarizes twelve runs of a native Lean 4.35.0 executable. The
second task forces all 32 data bytes as well as the scale.}
\label{tab:timing}
\begin{tabular}{@{}llrrr@{}}
\toprule
Readout & Implementation & Minimum & Median & Maximum\\
\midrule
Scale & Library & 9.905 & 9.963 & 10.081\\
      & Shared peak & 3.516 & 3.538 & 3.699\\
      & Screened & 0.356 & 0.371 & 0.396\\
\midrule
All bytes & Library & 10.430 & 10.660 & 10.969\\
          & Shared peak & 3.991 & 4.121 & 4.243\\
          & Screened & 0.829 & 0.866 & 0.899\\
\bottomrule
\end{tabular}
\end{table}

Starting at block zero, we took every seventeenth block of the stored
stream. The test stopped on 20,046 of them. Before timing, we compared
all bytes of all three encoders on every sample. Each timed pass
consumed predecoded blocks and accumulated a checksum of the requested
bytes. The full readout forces the coefficient functions without writing
a file. After one warm-up per variant and task we ran all six orders
twice, using a monotone clock and one Lean thread pinned to a logical CPU
on a shared AMD EPYC 9654 Linux host.

The difference between the first two rows of Table~\ref{tab:timing}
shows why the control matters. Even against the shared-peak version,
screening reduces the median time for a full readout from 4.121 to
0.866 seconds. The smaller relative change for a full block is expected
since packing still visits every lane. These observations apply to this
Lean executable and sample. Neither a vectorized kernel nor model
inference was timed.

\section{Reproduction and scope}

The base artifact is \href{\githome/lean-microscaling/tree/c7a25c9a7d8365453bc904ad194d8243eb923480}{\texttt{lean-microscaling} at \texttt{c7a25c9a7}}.
For a first run from the extracted paper, use
\code{python3 -S anc/clients.py ROOT}, where \code{ROOT} contains
the named checkout. This builds the imports and checks the two printed
clients, including the supplementary \code{Peak.lean}. The proofs and
independent experiments are under \code{anc/}. Let \code{A} be the absolute
path of that directory. From a checkout of the linked revision, run
\begin{lstlisting}
lake build
lake env lean --trust=0 -DwarningAsError=true "$\$$A/Peak.lean"
lake env lean --trust=0 -DwarningAsError=true "$\$$A/Length.lean"
python3 "$\$$A/mx_sweep.py" . > sweep.json
diff -u "$\$$A/mx_sweep.json" sweep.json
python3 "$\$$A/weights.py" r18.safetensors > weights.json
diff -u "$\$$A/weights.json" weights.json
python3 -S "$\$$A/timing.py" r18.safetensors --check > timing.json
\end{lstlisting}
The toolchain file specifies Lean 4.35.0. The Python drivers use only
the standard library. The weights driver downloads the checkpoint if
absent, checks its SHA-256 digest and builds \code{Weights.lean} in
a temporary Lake package. The timing driver accepts an optional
\code{--cpu} index on Linux. Its \code{--check} compares the sample
digest, branch counts and checksums with the archived run. The raw
durations in \code{anc/timing.json} are observations and will vary on
repetition. The five principal formal results print their
axiom dependencies, which are propositional extensionality, classical
choice and quotient soundness. The separate suite
\code{scripts/check.sh} also compares 602 optima with exhaustive
search, covering the exponent clamps and representable blocks.
The supplementary driver also checks the sharpness blocks at each
length limit and one entry beyond, against all 255 finite scales.
The Lean proof uses an equivalent rescaling with default byte 2 so
the quarter grid is exactly the smallest representable scale.

The result assumes a single shared scale, independent legal coefficients
and equal coordinate weights in a squared-error objective. A weighted
objective changes the amount the other coordinates can save.
For example, making the 31 small coordinates sufficiently important
can overturn a peak comparison that holds here. A dot product
introduces cancellation across coordinates and cannot be optimized by
substituting its final error into the separable proof.
The exact arithmetic also leaves a concrete implementation question.
A fixed-width selector must establish that the products used in the
integer tests and the loss comparison cannot overflow, or must replace
them by equivalent bounded comparisons.

\section{Conclusion}
A single maximum gives a complete stopping test for a block of
32 signed MXINT8 elements. Its lower endpoint is determined by the
largest possible improvement on 31 half-steps. Its upper endpoint
is a scalar rounding boundary. These different mechanisms explain
both the width of the interval and the fact that only one end depends
on the extra negative code. The equality at the scale interface lets a client carry the library's
byte and round-trip guarantees through a change of search procedure.

\section*{Acknowledgment}
A generative AI tool (AI) drafted the manuscript and assisted with
the literature review, supplementary Lean proofs, experiments and
typesetting.

\end{document}